\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={All Cube Sections Within 15 Degrees of Every Coordinate Axis Satisfy Hadwiger's (1957) Illumination Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Illumination of cube sections near all coordinate axes]{All Cube Sections Within 15 Degrees of Every Coordinate Axis Satisfy Hadwiger's (1957) Illumination Conjecture}
\author{Dave Goel}
\subjclass[2020]{Primary 52A20; Secondary 52C17, 52B11, 60G42}
\keywords{Hadwiger illumination conjecture, illumination number, cube sections, zonotopes, martingale rounding, Brascamp--Lieb inequality, parallelotopes}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25739973}{December 29, 2026, 05:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TBWPP.PVWCV}{mathpreprints.org/TBWPP.PVWCV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture asserts that the boundary of every
$d$-dimensional convex body can be illuminated by at most $2^d$ directions,
and that only parallelotopes need all $2^d$. We prove it for all sections of
cubes, in every codimension, that make a small angle with every coordinate
axis. Let $K=\{x\in[-1,1]^n : Wx=c\}$ be a $d$-dimensional section meeting the
open cube, where $W$ has $r=n-d\ge1$ orthonormal rows and columns
$w_1,\dots,w_n\in\mathbb{R}^r$. Then $\|w_j\|$ is the sine of the angle between
the $j$th coordinate axis and the linear space $\ker W$ parallel to $K$. We
prove that the illumination number satisfies $I(K)<2^d$ whenever
$\max_j\|w_j\|\le 13/50$, which allows all angles up to $15^\circ$. No
symmetry or general position is assumed. Large columns may be exempted along
a subspace: if $P$ is an orthogonal projection of $\mathbb{R}^r$ of rank
$r-t$, $0\le t<r$, and $\delta=\max_j\|Pw_j\|$, then $I(K)<2^d$ whenever $(t\le r/9,\ \delta\le 1/6)$,
$(t\le r/5,\ \delta\le 1/8)$, or $(t\le r/3,\ \delta\le 1/17)$. If the closed
ball of radius $\sqrt{r}\,\max_j\|w_j\|$ around $c$ lies in the interior of
the zonotope $W[-1,1]^n$, the threshold $13/50$ improves to $3/10$. In
contrast, every parallelotope section satisfies $\max_j\|w_j\|\ge 1/\sqrt{2}$,
an angle of at least $45^\circ$, and this is sharp. The proof rounds the
vertices of $K$ to cube vertices by a martingale, at a cost $M$ given by
nested least eigenvalues, repairs at most $k$ signs on each zonotope face of
codimension $k$, and counts the resulting cube vertices by a geometric
Gaussian product inequality and random sampling of columns. An explicit
example of codimension two shows that $M$ can succeed where, at the same
parameters, the simpler cost given by the column lengths of linearly
independent sets fails. The general case $\max_j\|w_j\|>13/50$, and with it
the full conjecture, remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/TBWPP.PVWCV}{mathpreprints.org/TBWPP.PVWCV} and \href{https://github.com/david44hello/paper_hadwiger_illumination_cube_sections/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 05:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25739973}{doi:10.5281/zenodo.25739973} (latest \href{https://doi.org/10.5281/zenodo.25739972}{25739972}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_cube_sections/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_cube_sections/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

For a compact convex body $K$ of dimension $d\ge 1$ in an affine space,
a nonzero direction $v$ parallel to the affine hull of $K$
\emph{illuminates} a point $x$ of the relative boundary $\partial K$ if
$x+\varepsilon v$ lies in the relative interior of $K$ for some
$\varepsilon>0$. The \emph{illumination number} $I(K)$ is the least
number of directions illuminating every point of $\partial K$. The
conjecture of Hadwiger \cite{H}, Gohberg and Markus \cite{GM}, and
Boltyanski \cite{Bo} asserts that $I(K)\le 2^d$, with equality if and only
if $K$ is a $d$-dimensional parallelotope; equivalently, $K$ is covered by
at most $2^d$ smaller homothetic copies of itself, with the same case of
equality. Levi \cite{L} settled dimension
two, and Aiger, Har-Peled and \v{Z}u\v{z}i\'c \cite{AHZ} proved the upper
bound $8$ in dimension three. In general dimension, Gorodzha \cite{Go} proved
the sharp bound $2^d$ and its equality characterization for fractional
illumination, Korsky \cite{Ko} obtained $I(K)\le Cd\,2^d$ for an absolute
constant $C$, and Ivanov \cite{Iv} proved the conjecture for primitive
polytopes, those that become unbounded when any one of their defining
halfspaces is omitted. The general conjecture remains open.

We study $d$-dimensional sections of the signed $n$-cube $[-1,1]^n$ by
an affine subspace of arbitrary codimension $r=n-d$ ($1\le r<n$),
\[
 K=\{x\in[-1,1]^n : Wx=c\},
\]
where $W\in\mathbb{R}^{r\times n}$ has orthonormal rows ($WW^{\mathsf T}=I_r$)
and $K$ meets the open cube $(-1,1)^n$. Meeting $(-1,1)^n$ ensures that
$K$ has affine dimension $d=n-r$ and excludes boundary-fixed coordinates,
while still allowing constant coordinates with values in $(-1,1)$ (those with
$\|w_j\|=1$) and zero columns. The columns $w_1,\dots,w_n\in\mathbb{R}^r$
of $W$ are the orthogonal projections of the standard basis vectors
$e_1,\dots,e_n$ onto the $r$-dimensional normal space $\operatorname{row}(W)$,
expressed in an orthonormal basis, so $\sum_{j=1}^n w_j w_j^{\mathsf T}=I_r$.
Throughout, all norms are Euclidean. We impose no general-position or
symmetry condition on $W$ or $c$, and we do not require that a coordinate
$x_j$ takes all values in $[-1,1]$ on $K$. Notice that any
$d$-polytope whose facets belong to at most $d+r$ distinct unoriented
normal directions (whether or not every opposite supporting hyperplane
is itself a facet) is affinely equivalent to such a section of
$[-1,1]^{d+r}$ after normalizing each pair of parallel supporting
hyperplanes to $[-1,1]$; if there are fewer than $d+r$ normal directions,
the unused coordinates are constants in $(-1,1)$.

Conversely, such a section $K$ has at most $r$ facet directions beyond the
$d$ directions of a parallelotope. The companion paper \cite{G} proves
the conjecture for all polytopes with at most $d+2$ facet directions, that is,
for $r\le 2$ without any condition on the columns $w_j$, and for several
classes with more facet directions. Here the codimension is arbitrary, and
the condition is on the lengths of the columns. These lengths are angles:
since $\|w_j\|$ is the length of the orthogonal projection of $e_j$ onto
$\operatorname{row}(W)=(\ker W)^{\perp}$, it is the sine of the angle between
the $j$th coordinate axis and the linear space $\ker W$ parallel to $K$. Our
first theorem covers all sections for which these $n$ angles are at most
$15^\circ$, because $\sin 15^\circ<0.2589<13/50$. Since
$\sum_{j=1}^n\|w_j\|^2=r$, its hypothesis forces $n\ge(2500/169)\,r$, so these
sections have dimension $d>13.7\,r$.

\begin{theorem}[Uniform projection threshold]\label{thm:uniform}
If $\max_{1\le j\le n}\|w_j\|\le 13/50$, then $I(K)<2^d$.
\end{theorem}

\begin{theorem}[Exceptional normal subspaces]\label{thm:exceptional}
Let $P$ be an orthogonal projection in $\mathbb{R}^r$ of rank $l=r-t$
with $0\le t<r$, and put $\delta=\max_{1\le j\le n}\|Pw_j\|$. Then
$I(K)<2^d$ in each of the following regimes:
\begin{enumerate}
\item $t\le r/9$ and $\delta\le 1/6$;
\item $t\le r/5$ and $\delta\le 1/8$;
\item $t\le r/3$ and $\delta\le 1/17$.
\end{enumerate}
\end{theorem}

Both theorems are consequences of a general anisotropic bound that also
exploits spectral structure among nearly dependent columns. Fix any
orthogonal projection $P$ in $\mathbb{R}^r$ of rank $l=r-t\ge 1$
($0\le t<r$), without the size restrictions on $t$ or $\delta$ in
Theorem~\ref{thm:exceptional}. Let $V\in\mathbb{R}^{l\times n}$
represent $PW$ in orthonormal coordinates on $\operatorname{im}(P)$,
with columns $v_j$ and squared lengths $a_j=\|v_j\|^2=\|Pw_j\|^2$
($\sum_{j=1}^n v_j v_j^{\mathsf T}=I_l$, $\sum_{j=1}^n a_j=l$). Choose
positive column weights $\theta_j>0$ and $\gamma_j>0$, and define
\[
 Q=\sum_{j=1}^n \theta_j v_j v_j^{\mathsf T}\in\mathbb{R}^{l\times l},
 \qquad
 R=Q^{-1/2}V\in\mathbb{R}^{l\times n},
\]
writing $R_j$ for the $j$-th column of $R$, and $R_F$, $V_F$, $W_F$ for
the submatrices of columns indexed by $F\subseteq[n]=\{1,\dots,n\}$.
Because $\sum v_j v_j^{\mathsf T}=I_l$ and $\min_j\theta_j>0$, the
matrix $Q$ is symmetric positive definite and $R$ has rank $l$. For each
nonempty subset $F\subseteq[n]$, define
\begin{equation}\label{eq:lambda}
 \lambda(F)
 =\min\left\{
   \frac{\|Ru\|^2}{\sum_{j\in F}\gamma_j u_j^2}
   : u\in\mathbb{R}^n\setminus\{0\},\ \operatorname{supp}(u)\subseteq F
 \right\},
\end{equation}
which is the least eigenvalue of the Gram matrix of the vectors
$R_j/\sqrt{\gamma_j}$ ($j\in F$). Define the \emph{nested rounding cost}
\begin{equation}\label{eq:Mdef}
 M=\max_{(j_1,\dots,j_l)}\sum_{i=1}^l \gamma_{j_i}\,\lambda(\{j_1,\dots,j_i\}),
\end{equation}
where the maximum runs over all ordered bases $(j_1,\dots,j_l)$ of
column indices of $R$ (i.e., $l$-tuples of distinct indices with
$\operatorname{rank} R_{\{j_1,\dots,j_l\}}=l$). Testing $u=e_{j_i}$
in~\eqref{eq:lambda} yields
$\gamma_{j_i}\lambda(\{j_1,\dots,j_i\})\le\|R_{j_i}\|^2$, so $M$ is at most the
\emph{independent-set cost} $M_{\mathrm{ind}}$:
\begin{equation}\label{eq:Mindep}
 M\le M_{\mathrm{ind}}:=\max\Bigl\{\sum_{j\in F}\|R_j\|^2
   : F\subseteq[n],\ \operatorname{rank} R_F=|F|\Bigr\}.
\end{equation}
When $\theta_j=\sigma^2$ for all $j$, $Q=\sigma^2 I_l$ and
$M_{\mathrm{ind}}=\sigma^{-2}M_{\mathrm{proj}}\le \sigma^{-2}l\delta^2$,
where $M_{\mathrm{proj}}=\max\{\sum_{j\in F}a_j : F\subseteq[n],\ \operatorname{rank} V_F=|F|\}$.

\begin{theorem}[Anisotropic spectral counting bound]\label{thm:master}
Let $0<z\le 1/3$, $q=z^2$, and $C_z=(1+z)/(2(1-z))\le 1$. Let
$T\subseteq[n]$ be a random subset of size $l=r-t$ whose column
submatrix $W_T$ has rank $l$ almost surely, with marginal inclusion
probabilities $b_j=\Pr(j\in T)$. For each $j$ with $a_j>0$, choose any
upper bound
\[
 B_j\ge \mathbb{E}\bigl|\cos(\sqrt{a_j/\theta_j}\,G)\bigr|^{1/a_j},
\]
where $G\sim\mathcal{N}(0,1)$, and set $B_j=1$ when $a_j=0$ (so
$B_j^0=1$). Then
\begin{equation}\label{eq:master-general}
 \frac{I(K)}{2^n}
 \le \exp\!\left(\frac{M}{2}\right) q^{-t}\sqrt{\det Q}
 \left(\prod_{a_j>0}\theta_j^{-a_j/2}\right)
 \prod_{b_j>0}\left(B_j^{a_j/b_j}+\frac{(1-q)C_z^{1/b_j}}{q}\right)^{b_j}
 \prod_{b_j=0}\max\bigl(B_j^{a_j},C_z\bigr).
\end{equation}
In particular, choosing an $l$-element subset $T$ with probability
$(\det V_T)^2$, for which $b_j=a_j$, and setting
$E_j=(1-q)C_z^{1/a_j}/q$ for $a_j>0$, we have
\begin{equation}\label{eq:master-det}
 \frac{I(K)}{2^n}
 \le \exp\!\left(\frac{M}{2}\right) q^{-t}\sqrt{\det Q}
 \prod_{a_j>0}\left(\frac{B_j+E_j}{\sqrt{\theta_j}}\right)^{a_j}.
\end{equation}
\end{theorem}

Because $I(K)/2^d=2^r\cdot I(K)/2^n$, the condition $I(K)<2^d$ holds
whenever the right-hand side of~\eqref{eq:master-general}
or~\eqref{eq:master-det} is strictly less than $2^{-r}$. In
Section~\ref{sec:example} we construct an explicit codimension-two
perturbation family where~\eqref{eq:master-det} with the nested cost $M$
proves $I(K)<2^d$, while replacing $M$ by $M_{\mathrm{ind}}$ at the same
parameters yields a bound strictly above $2^{-r}$.

The proof rounds each vertex of $K$ to a sign word $s\in\{-1,1\}^n$, a
vertex of the cube. When $Ws$ always lies in the interior of the zonotope
$Z=W[-1,1]^n$, no sign has to be changed afterwards,
and this raises the uniform threshold to $3/10$:

\begin{proposition}[Inner-ball sharpening]\label{prop:ball}
Let $\delta=\max_{1\le j\le n}\|w_j\|$. Suppose $\delta\le 3/10$ and
the closed ball of radius $\sqrt{r}\,\delta$ around $c$ is contained in
$\operatorname{int}(W[-1,1]^n)$. Then $I(K)<2^d$. The ball condition holds in
particular whenever $\|c\|+\sqrt{r}\,\delta<1/\delta$.
\end{proposition}

For central sections ($c=0$), the sufficient condition
$\sqrt{r}\,\delta<1/\delta$ holds whenever $r<1/\delta^4$; at
$\delta=3/10$ this covers all codimensions $r\le 123$.

Finally, we record a sharp lower bound on the maximum axis projection
of any parallelotope section of positive codimension:

\begin{proposition}[Parallelotope sharpness at $1/\sqrt{2}$]\label{prop:sharp}
If $K=\{x\in[-1,1]^n : Wx=c\}$ ($WW^{\mathsf T}=I_r$, $1\le r<n$,
meeting $(-1,1)^n$) is a $d$-dimensional parallelotope, then
$\max_{1\le j\le n}\|w_j\|\ge 1/\sqrt{2}$. Equality holds for
every $n\ge 2r$ with $K=\{x\in[-1,1]^n : x_{2i-1}+x_{2i}=0\text{ for }1\le i\le r\}$,
which is affinely equivalent to $[-1,1]^{n-r}$ and satisfies $I(K)=2^d$.
\end{proposition}

\begin{proof}
Write the $d$-dimensional parallelotope $K$ in the form
$K=x_0+\sum_{k=1}^d[-1,1]u_k$, where $u_1,\dots,u_d$ is a basis of
$\ker W$. Since $K\subseteq[-1,1]^n$, each coordinate $j\in[n]$ has
half-width
\begin{equation}\label{eq:halfwidth}
 \sum_{k=1}^d |(u_k)_j|\le 1.
\end{equation}
For each $k\in\{1,\dots,d\}$, let
\[
 S_k=\{j\in[n] : (u_k)_j\ne 0\text{ and }(u_m)_j=0\text{ for all }m\ne k\}.
\]
The sets $S_1,\dots,S_d$ are pairwise disjoint. Each facet
$F_k^+=x_0+u_k+\sum_{m\ne k}[-1,1]u_m$ of $K=H\cap[-1,1]^n$ (where
$H=\{x:Wx=c\}$) is supported by at least one cube facet $x_j=\pm 1$, so
$x_j$ is constant on $F_k^+$ and nonconstant on $K$; hence $j\in S_k$,
and every $S_k$ is nonempty.

Let $P_{\ker}=I_n-W^{\mathsf T}W$ be the orthogonal projection onto
$\ker W$, so $\|w_j\|^2=1-\|P_{\ker}e_j\|^2$.

\emph{Case 1: $|S_k|\ge 2$ for some $k$.}
Let $E=\mathbb{R}^{S_k}\subseteq\mathbb{R}^n$ and let $\bar u_k\in E$ be the
restriction of $u_k$ to $S_k$. Every $y\in E$ orthogonal to $\bar u_k$
satisfies $\langle y,u_m\rangle=0$ for all $m=1,\dots,d$, hence
$y\in(\ker W)^{\perp}$ and $P_{\ker}y=0$. Thus the positive semidefinite
contraction $\Pi_E P_{\ker}\Pi_E$ on $E$, where $\Pi_E$ is the orthogonal
projection onto $E$, has rank at most one, so
\[
 \sum_{j\in S_k}\|P_{\ker}e_j\|^2=\operatorname{tr}(\Pi_E P_{\ker}\Pi_E)\le 1.
\]
Hence $\min_{j\in S_k}\|P_{\ker}e_j\|^2\le 1/|S_k|\le 1/2$, giving
$\max_{j\in S_k}\|w_j\|^2\ge 1/2$.

\emph{Case 2: $|S_k|=1$ for every $k=1,\dots,d$.}
Relabeling coordinates so that $S_k=\{k\}$ for $1\le k\le d$, the single
coordinate $x_k$ must support both opposite facets $F_k^+$ and $F_k^-$,
so its half-width on $K$ is $1$; hence $|(u_k)_k|=1$. Replacing $u_k$ by
$-u_k$ if needed, we have $(u_k)_k=1$ and $(u_k)_m=0$ for all $m\ne k$ in
$\{1,\dots,d\}$.
Since $n-d=r\ge 1$, choose any $j\in[n]\setminus\{1,\dots,d\}$ and put
$\eta_k=(u_k)_j$. The vector $z=e_j-\sum_{k=1}^d \eta_k e_k$ satisfies
$\langle z,u_m\rangle=\eta_m-\eta_m=0$ for every $m=1,\dots,d$, so
$z\in(\ker W)^{\perp}=\operatorname{row}(W)$. By~\eqref{eq:halfwidth},
$\sum_{k=1}^d \eta_k^2\le (\sum_{k=1}^d |\eta_k|)^2\le 1$, and therefore
\[
 \|w_j\|^2=\|(I_n-P_{\ker})e_j\|^2
 \ge\frac{\langle e_j,z\rangle^2}{\|z\|^2}
 =\frac{1}{1+\sum_{k=1}^d \eta_k^2}\ge\frac{1}{2}.
\]
In both cases $\max_j\|w_j\|\ge 1/\sqrt{2}$. For the equality example,
the $r$ orthonormal rows $(e_{2i-1}+e_{2i})/\sqrt{2}$ give $\|w_j\|=1/\sqrt{2}$
for $j\le 2r$ and $\|w_j\|=0$ for $j>2r$.
\end{proof}

\section{Nested least-eigenvalue martingale rounding}

We first prove the rounding bound in the anisotropic metric $Q^{-1}$.

\begin{lemma}[Weighted martingale rounding]\label{lem:rounding}
Let $R\in\mathbb{R}^{l\times n}$ have rank $l\ge 1$, let $\gamma_j>0$,
and define $\lambda(F)$ and $M$ by~\eqref{eq:lambda}--\eqref{eq:Mdef}.
Then for every $x\in[-1,1]^n$ there exists a sign word $s\in\{-1,1\}^n$
agreeing with $x$ on every coordinate with $|x_j|=1$ and satisfying
\begin{equation}\label{eq:round}
 \|R(s-x)\|^2\le M.
\end{equation}
Moreover, $M$ equals the maximum of
$\sum_{i=1}^n \gamma_{j_i}\lambda(\{j_1,\dots,j_i\})$ over all
permutations $(j_1,\dots,j_n)$ of $[n]$; in particular, for fixed
$\gamma_j>0$, $M$ depends continuously on $R$.
\end{lemma}

\begin{proof}
Note that $\lambda(F)\ge 0$, $\lambda(F)=0$ if and only if
$\operatorname{rank} R_F<|F|$, and $\lambda(F')\ge\lambda(F)$ whenever
$\emptyset\ne F'\subseteq F$.

Start at $x(1)=x$. At step $i\ge 1$, let $F_i=\{j\in[n] : |x(i)_j|<1\}$.
If $F_i=\emptyset$, stop. Otherwise pick a nonzero vector $u$ supported
on $F_i$ attaining the minimum in~\eqref{eq:lambda}, the same $u$ whenever
$F_i$ is the same set, so
$\|Ru\|^2=\lambda_i\sum_{j\in F_i}\gamma_j u_j^2$ where
$\lambda_i=\lambda(F_i)$. Since $x(i)_j\in(-1,1)$ for all $j\in F_i$ and
$u\ne 0$ is supported on $F_i$, the feasible parameters
$\{\alpha\in\mathbb{R} : x(i)+\alpha u\in[-1,1]^n\}$ form a closed
bounded interval $[\alpha_-,\alpha_+]$ with $\alpha_-<0<\alpha_+$, and
each endpoint $x(i)+\alpha_{\pm}u$ freezes at least one coordinate in
$F_i$ while keeping all previously frozen coordinates fixed. Set
$x(i+1)=x(i)+\Delta_i$, where $\Delta_i=\alpha_+ u$ with probability
$-\alpha_-/(\alpha_+-\alpha_-)$ and $\Delta_i=\alpha_- u$ with
probability $\alpha_+/(\alpha_+-\alpha_-)$, conditionally independent
of the past given $x(i)$. Each step strictly shrinks $F_i$, so the
process terminates in $T\le n$ steps at a random word $s=x(T+1)\in\{-1,1\}^n$
agreeing with $x$ on all initially frozen entries. We put $\Delta_i=0$ for
$i>T$ and let $\mathcal{F}_i$ be the $\sigma$-algebra generated by the first $i$
steps, so that all sums below run over at most $n$ steps.

Because $\mathbb{E}[\Delta_i\mid\mathcal{F}_{i-1}]=0$, the vector
martingale increments $R\Delta_i$ are orthogonal in expectation across
distinct steps, so
\[
 \mathbb{E}\|R(s-x)\|^2=\mathbb{E}\sum_{i=1}^T\|R\Delta_i\|^2.
\]
Define the potential $U_i=\sum_{j=1}^n\gamma_j(1-x(i)_j^2)$ and
$\Gamma(F)=\sum_{j\in F}\gamma_j$ (with $\Gamma(\emptyset)=0$). Since
$U_i-U_{i+1}=\sum_j\gamma_j(2x(i)_j\Delta_{ij}+\Delta_{ij}^2)$ and
$\mathbb{E}[\Delta_{ij}\mid\mathcal{F}_{i-1}]=0$, we have
\[
 \mathbb{E}\bigl[\|R\Delta_i\|^2\mid\mathcal{F}_{i-1}\bigr]
 =\lambda_i\,\mathbb{E}\Bigl[\sum_j\gamma_j\Delta_{ij}^2\;\Big|\;\mathcal{F}_{i-1}\Bigr]
 =\lambda_i\,\mathbb{E}[U_i-U_{i+1}\mid\mathcal{F}_{i-1}].
\]
This holds on the event $i\le T$, which is determined by the first $i-1$
steps; for $i>T$ the increments are $0$. Summing over $i$ gives
$\mathbb{E}\|R(s-x)\|^2=\mathbb{E}\sum_{i=1}^T\lambda_i(U_i-U_{i+1})$.
On each realized path, $U_{T+1}=0$ and $F_{T+1}=\emptyset$. Putting
$\lambda_0=0$, we have $0=\lambda_0\le\lambda_1\le\dots\le\lambda_T$ and
$U_i\le\Gamma(F_i)$ for all $i$. Summation by parts pathwise yields
\[
 \sum_{i=1}^T\lambda_i(U_i-U_{i+1})
 =\sum_{i=1}^T(\lambda_i-\lambda_{i-1})U_i
 \le\sum_{i=1}^T(\lambda_i-\lambda_{i-1})\Gamma(F_i)
 =\sum_{i=1}^T\lambda(F_i)\,\Gamma(F_i\setminus F_{i+1}).
\]
If a step freezes several indices $F_i\setminus F_{i+1}=\{h_1,\dots,h_m\}$,
monotone growth of $\lambda$ under subset shrinkage gives
$\lambda(F_i)\Gamma(F_i\setminus F_{i+1})\le\sum_{p=1}^m\gamma_{h_p}\lambda(F_i\setminus\{h_1,\dots,h_{p-1}\})$.
Listing the elements of $F_1$ in reverse order of this one-by-one
removal as $k_1,\dots,k_{|F_1|}$, the pathwise sum is bounded by
$\sum_{p=1}^{|F_1|}\gamma_{k_p}\lambda(\{k_1,\dots,k_p\})$. Every
summand beyond the largest prefix $m$ with
$\operatorname{rank} R_{\{k_1,\dots,k_m\}}=m$ vanishes. Extending
$\{k_1,\dots,k_m\}$ to an ordered basis of columns of $R$ adds only
nonnegative terms and shows that the pathwise sum is at most $M$
(trivially $0\le M$ if $F_1=\emptyset$). Choosing an outcome $s$ with
$\|R(s-x)\|^2\le\mathbb{E}\|R(s-x)\|^2\le M$ proves~\eqref{eq:round}.

For the permutation identity, extending any ordered basis to a
permutation of $[n]$ adds only zero terms after position $l$; conversely,
any permutation's nonzero terms form a linearly independent prefix that
extends to an ordered basis with at least as large a sum. Each Gram
matrix least eigenvalue $\lambda(F)$ is continuous in $R$, so the finite
maximum over permutations is continuous.
\end{proof}

\section{Zonotope-face repair and geometric Gaussian product bound}

\begin{lemma}[$k$-flip zonotope-face repair]\label{lem:repair}
Let $x$ be a vertex of $K=\{y\in[-1,1]^n : Wy=c\}$ and let
$s\in\{-1,1\}^n$ agree with $x$ on every coordinate with $|x_j|=1$.
Let $Z_s$ be the minimal face of the zonotope $Z=W[-1,1]^n$ containing
$Ws$, let $u\in\mathbb{R}^r$ expose $Z_s$ (with $u=0$ if $Ws\in\operatorname{int}(Z)$),
and set
\[
 S=\{j\in[n] : u\cdot w_j\ne 0\},\qquad
 D=[n]\setminus S,\qquad
 L=\operatorname{span}\{w_j : j\in D\},\qquad
 k=r-\dim L.
\]
Then:
\begin{enumerate}
\item $D=\{j\in[n] : w_j\in L\}$ and $S=\{j\in[n] : w_j\notin L\}$, so
$S$ and $k$ are uniquely determined by the subspace $L$;
\item for fixed $L$ and $m=|S|$, the number of possible restrictions
$s|_S$ is at most $\nu(m,k):=\sum_{i=0}^k\binom{m}{i}$;
\item there exists a repaired word $s'\in\{-1,1\}^n$ agreeing with $s$
on $D$, differing from $s$ in at most $k$ coordinates of $S$ (with
$s'=s$ when $k=0$), agreeing with $x$ on every coordinate with $|x_j|=1$,
and admitting a direction $\xi\in\ker W$ with $s'_j \xi_j<0$ for every
nonconstant coordinate $j$, that is, for every $j$ such that $x_j$ is not
constant on $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Maximizing $u\cdot Wz=\sum_j z_j(u\cdot w_j)$ over $z\in[-1,1]^n$ fixes
$z_j=\operatorname{sgn}(u\cdot w_j)$ on $S$ and leaves $z_j\in[-1,1]$
free on $D$. Thus $Z_s=\sum_{j\in S}s_j w_j+W_D[-1,1]^D$, and
minimality of $Z_s$ means that $\sum_{j\in D}s_j w_j$ lies in the
relative interior of $W_D[-1,1]^D$ inside $L$. In particular $u\in L^{\perp}$,
so $w_j\in L$ implies $u\cdot w_j=0$ and hence $j\in D$; the converse is
immediate, proving~(1). Moreover, the signed vectors $\{s_j w_j : j\in D\}$
positively span $L$: if a nonzero vector $h\in L$ satisfied
$h\cdot(s_j w_j)\ge 0$ for all $j\in D$, then $h$ would maximize over
$W_D[-1,1]^D$ at the relative interior point $\sum_{j\in D}s_j w_j$,
forcing $h\perp L$, a contradiction. Consequently, every $h\in L$ is a
\emph{strictly} positive linear combination of $\{s_j w_j : j\in D\}$: write
$h-\sum_{j\in D}s_j w_j=\sum_{j\in D}\kappa_j s_j w_j$ with $\kappa_j\ge 0$, and
add $1$ to every coefficient.

For~(2), if $k=0$ then $S=\emptyset$ and $\nu(0,0)=1$. For $k\ge 1$,
each restriction $s|_S$ is the vector of strict signs of the $m$
homogeneous linear forms $h\mapsto h\cdot w_j$ ($j\in S$) on the
$k$-dimensional space $L^{\perp}$. The number of open regions cut out by
$m$ central hyperplanes in $\mathbb{R}^k$ is at most $\nu(m,k)$ (in fact
at most $2\sum_{i=0}^{k-1}\binom{m-1}{i}$): each added hyperplane
divides at most as many regions as the number of regions induced on that
hyperplane by the preceding ones, giving the bound by induction and
Pascal's identity.

For~(3), choose $y^{\circ}\in K\cap(-1,1)^n$ and set $\xi^{\circ}=y^{\circ}-x\in\ker W$.
Let $F=\{j\in[n] : |x_j|<1\}$ be the fractional coordinates of $x$. For
every frozen coordinate $j\notin F$, we have $s_j=x_j$ and
$\alpha_j:=-s_j \xi^{\circ}_j=1-x_j y^{\circ}_j>0$. Since
$\sum_{j=1}^n \xi^{\circ}_j w_j=0$, projecting orthogonally onto $L^{\perp}$
(writing $\tilde{w}_j=\Pi_{L^{\perp}}w_j$) gives
\[
 \sum_{j\in S\setminus F}\alpha_j(s_j\tilde{w}_j)
 +\sum_{j\in S\cap F}(-s_j \xi^{\circ}_j)(s_j\tilde{w}_j)=0.
\]
Choose a basis $B\subseteq S\cap F$ of
$\operatorname{span}\{\tilde{w}_j : j\in S\cap F\}\subseteq L^{\perp}$,
so $|B|\le k$ (with $B=\emptyset$ when $k=0$, since $S=\emptyset$).
Assign coefficient $\alpha_j=1$ to every $j\in(S\cap F)\setminus B$.
Because $\sum_{j\in S\setminus F}\alpha_j s_j\tilde{w}_j$ already lies
in $\operatorname{span}\{\tilde{w}_j : j\in S\cap F\}=\operatorname{span}\{\tilde{w}_j : j\in B\}$,
there exist unique coefficients $\alpha_j\in\mathbb{R}$ ($j\in B$) such
that $\sum_{j\in S}\alpha_j(s_j\tilde{w}_j)=0$. Note that every constant
coordinate $j$ (where $e_j\in\operatorname{row}(W)$) has $\|w_j\|=1$ and
$w_j\perp w_i$ for all $i\ne j$, so $j\in S\cap F$ (as $|x_j|=|y^{\circ}_j|<1$
and $w_j$ splits orthogonally off the zonotope); in particular $j\in B$
since $\tilde{w}_j=w_j\ne 0$ is orthogonal to all other $\tilde{w}_i$, and
its solved coefficient $\alpha_j$ is necessarily $0$.

The vector $\sum_{j\in S}\alpha_j s_j w_j$ lies in $L$, so we may choose
strictly positive coefficients $\alpha_j>0$ ($j\in D$) with
$\sum_{j\in D}\alpha_j s_j w_j=-\sum_{j\in S}\alpha_j s_j w_j$. Setting
$\xi_j=-\alpha_j s_j$ gives $\xi\in\ker W$ with $s_j \xi_j=-\alpha_j<0$ for
every $j\notin B$. Since a nonconstant coordinate is not identically zero
on $\ker W$, a sufficiently small perturbation of $\xi$ inside $\ker W$
makes $\xi_j\ne 0$ for every nonconstant $j$ while preserving all strict
signs $s_j \xi_j<0$ for $j\notin B$. Define $s'_j=-\operatorname{sgn}(\xi_j)$
for nonconstant $j$ and $s'_j=s_j$ for constant $j$. Then $s'$ differs from
$s$ only on $B\subseteq S\cap F$ (at most $k$ coordinates, hence $s'=s$
when $k=0$), agrees with $x$ on all frozen coordinates $j\notin F$, and
satisfies $s'_j \xi_j<0$ for every nonconstant $j$.
\end{proof}

We next prove a Gaussian product inequality. It is a form of the geometric
Brascamp--Lieb inequality of Brascamp and Lieb \cite{BL} and Ball \cite{Ba}, and
the monotonicity of such products along the heat flow is due to Carlen, Lieb and
Loss \cite{CLL} and Bennett, Carbery, Christ and Tao \cite{BCCT}. We include a
short self-contained proof.

\begin{lemma}[Geometric Gaussian product inequality]\label{lem:bl}
Let $u_1,\dots,u_m\in\mathbb{R}^l$ be unit vectors and $a_1,\dots,a_m>0$
satisfy $\sum_{j=1}^m a_j u_j u_j^{\mathsf T}=I_l$. Let
$f_1,\dots,f_m:\mathbb{R}\to[0,\infty)$ be bounded continuous functions,
and let $G_l\sim\mathcal{N}(0,I_l)$ and $G\sim\mathcal{N}(0,1)$. Then
\begin{equation}\label{eq:bl}
 \mathbb{E}\prod_{j=1}^m f_j(u_j\cdot G_l)^{a_j}
 \le \prod_{j=1}^m \bigl(\mathbb{E} f_j(G)\bigr)^{a_j}.
\end{equation}
\end{lemma}

\begin{proof}
Convolving each $f_j$ with a narrow centered Gaussian and adding a small
positive constant yields smooth functions bounded above and bounded away
from zero with bounded first and second derivatives; by dominated
convergence it suffices to prove~\eqref{eq:bl} for such $f_j$. For
$\tau\in[0,1]$ and $x\in\mathbb{R}$, set
$h_j(\tau,x)=\mathbb{E}f_j(x+\sqrt{1-\tau}\,G)$ and
$H(\tau,y)=\prod_{j=1}^m h_j(\tau,u_j\cdot y)^{a_j}$. Gaussian integration by
parts gives $\partial_\tau h_j=-\frac{1}{2}\partial_{xx} h_j$ on $(0,1)$.
Writing $\beta_j=(\partial_x\log h_j)(\tau,u_j\cdot y)$, a direct
differentiation of $\log H$ yields
\[
 (\partial_\tau+\tfrac{1}{2}\Delta_y)H
 =\frac{H}{2}\Bigl(\Bigl\|\sum_{j=1}^m a_j\beta_j u_j\Bigr\|^2
   -\sum_{j=1}^m a_j\beta_j^2\Bigr)\le 0,
\]
because the matrix with columns $\sqrt{a_j}\,u_j$ has orthonormal rows
and hence operator norm $1$. For $\tau\in(0,1)$, differentiating
$\Phi(\tau)=\mathbb{E}H(\tau,\sqrt{\tau}\,G_l)$ under the expectation (justified
by the uniform bounds on $h_j$ and its derivatives) and applying
Gaussian integration by parts yields
$\Phi'(\tau)=\mathbb{E}[(\partial_\tau+\frac{1}{2}\Delta_y)H(\tau,\sqrt{\tau}\,G_l)]\le 0$.
Thus $\Phi(1)\le\Phi(0)$, which is~\eqref{eq:bl}.
\end{proof}

\section{Proof of Theorem~\ref{thm:master} and Proposition~\ref{prop:ball}}

\begin{proof}[Proof of Theorem~\ref{thm:master}]
Write $c_P:=Vx\in\mathbb{R}^l$ for $x\in K$; this is the coordinate vector of
$Pc$ in $\operatorname{im}(P)$ and does not depend on $x$.
For each vertex $x$ of $K$, apply Lemma~\ref{lem:rounding} to obtain a
word $s\in\{-1,1\}^n$ agreeing with $x$ on all frozen coordinates and
satisfying $\|R(s-x)\|^2\le M$, i.e., $\|Q^{-1/2}(Vs-c_P)\|^2\le M$.
Apply Lemma~\ref{lem:repair} to $(x,s)$ to obtain a repaired word $s'$
assigned to the flat $L$ (with complement $S$, $m=|S|$, $k=r-\dim L$)
and a direction $\xi\in\ker W$ with $s'_j \xi_j<0$ for every nonconstant $j$.
This condition on $\xi$ involves only $W$ and $s'$, so we fix one direction
$\xi=\xi(s')$ for each repaired word. It illuminates every vertex assigned to
$s'$, because $s'$ agrees with the vertex on its frozen coordinates. A
direction that illuminates a vertex of a face of $K$ also illuminates all
relative interior points of this face, by convexity. So it suffices to
illuminate the vertices, and $I(K)$ is at most the number of distinct
repaired words $s'$ across all flats $L$.

Here a \emph{flat} is a linear subspace spanned by columns of $W$. Fix a flat
$L$ with complement $S$, $D=[n]\setminus S$, $m=|S|$,
$k=r-\dim L$. By Lemma~\ref{lem:repair}(2)--(3), there are at most
$\nu(m,k)$ possible original patterns $s|_S$, and each produces at most
$\nu(m,k)$ repaired patterns $s'|_S$, while $s'|_D=s|_D$. Condition on a
fixed pattern $s|_S$, and let $\tilde{s}_D$ be uniform random signs on
$D$, with $\tilde{s}_j=s_j$ for $j\in S$. Since $Q\succ 0$, the characteristic function of
$Y\sim\mathcal{N}(0,Q^{-1})$ in $\mathbb{R}^l$ is
$\mathbb{E}[e^{iY\cdot\zeta}]=\exp(-\frac{1}{2}\|Q^{-1/2}\zeta\|^2)$. Taking
$\zeta=V\tilde{s}-c_P=\sum_{j\in D}\tilde{s}_j v_j+(\sum_{j\in S}s_j v_j-c_P)$
and applying Markov's inequality and Fubini's theorem yields
\begin{align*}
 \Pr\bigl(\|Q^{-1/2}(V\tilde{s}-c_P)\|^2\le M\bigr)
 &\le e^{M/2}\,\mathbb{E}_{\tilde{s}_D}\exp\!\left(-\tfrac{1}{2}\|Q^{-1/2}(V\tilde{s}-c_P)\|^2\right)\\
 &\le e^{M/2}\,\frac{\sqrt{\det Q}}{(2\pi)^{l/2}}
   \int_{\mathbb{R}^l}\exp\!\left(-\tfrac{1}{2}y^{\mathsf T}Qy\right)
   \prod_{j\in D}|\cos(v_j\cdot y)|\,dy,
\end{align*}
since the shift $\sum_{j\in S}s_j v_j-c_P$ contributes only a unit-modulus
phase.

For each $j$ with $a_j>0$, set $u_j=v_j/\sqrt{a_j}$, so
$\sum_{a_j>0}a_j u_j u_j^{\mathsf T}=I_l$ and $\sum_{a_j>0}a_j=l$.
Since $y^{\mathsf T}Qy=\sum_{a_j>0}a_j\theta_j(u_j\cdot y)^2$, the
integrand factors as $\prod_{a_j>0}g_j(u_j\cdot y)^{a_j}$, where
\[
 g_j(w)=\exp(-\theta_j w^2/2)|\cos(\sqrt{a_j}\,w)|^{1/a_j}\quad(j\in D),
 \qquad
 g_j(w)=\exp(-\theta_j w^2/2)\quad(j\in S).
\]
Choose $\rho>0$ large enough that $\rho^2\theta_j\ge 1$ for every $j$ with
$a_j>0$. Changing variables $y=\rho\eta$ and inserting
$\exp(-\|\eta\|^2/2)\prod_{a_j>0}\exp(a_j(u_j\cdot\eta)^2/2)=1$ gives
\[
 \frac{1}{(2\pi)^{l/2}}\int_{\mathbb{R}^l}\prod_{a_j>0}g_j(u_j\cdot y)^{a_j}\,dy
 =\rho^l\,\mathbb{E}_{G_l}\prod_{a_j>0}\bigl(e^{(u_j\cdot G_l)^2/2}g_j(\rho\,u_j\cdot G_l)\bigr)^{a_j}.
\]
Because $\rho^2\theta_j\ge 1$, each function $f_j(w)=e^{w^2/2}g_j(\rho w)$ is
continuous with $0\le f_j(w)\le 1$. Lemma~\ref{lem:bl} bounds the
expectation by $\prod_{a_j>0}(\mathbb{E}f_j(G))^{a_j}$. For each $j$
with $a_j>0$, substituting $w=\omega/(\rho\sqrt{\theta_j})$ gives
\[
 \mathbb{E}f_j(G)
 =\frac{1}{\sqrt{2\pi}}\int_{-\infty}^{\infty}g_j(\rho w)\,dw
 =\frac{1}{\rho\sqrt{\theta_j}}\cdot\frac{1}{\sqrt{2\pi}}
  \int_{-\infty}^{\infty}e^{-\omega^2/2}\,
  \begin{cases}|\cos(\sqrt{a_j/\theta_j}\,\omega)|^{1/a_j},&j\in D,\\ 1,&j\in S\end{cases}
  \,d\omega.
\]
The factors $\rho^{-a_j}$ multiply to $\rho^{-l}$, canceling $\rho^l$. Hence the
number $N_L$ of repaired words assigned to $L$ satisfies
\begin{equation}\label{eq:NL}
 \frac{N_L}{2^n}
 \le 2^{-m}\nu(m,k)^2\,e^{M/2}\sqrt{\det Q}
 \left(\prod_{a_j>0}\theta_j^{-a_j/2}\right)
 \prod_{j\in D,\,a_j>0} B_j^{a_j}.
\end{equation}

We now bound the sum over all flats $L$ by means of a random set of columns.
Draw
the random $l$-element subset $T\subseteq[n]$ ($\operatorname{rank} W_T=l$
almost surely) with marginals $b_j$. Fix probabilities $p_j\in(0,1)$ for
each $j$ with $b_j>0$. Conditionally independently given $T$, form a
random subset $R_{\mathrm{samp}}\subseteq[n]$ by:
\begin{itemize}
\item retaining each $j\in T$ with probability $1-p_j$ (dropping it with
probability $p_j$),
\item including each $j\notin T$ with probability $q$ (excluding it with
probability $1-q$).
\end{itemize}
Put $\widehat{L}=\operatorname{span}\{w_j : j\in R_{\mathrm{samp}}\}$.
For any fixed flat $L$ (including $L=\mathbb{R}^r$, $S=\emptyset$,
$m=k=0$), let $h=|T\cap S|$. Almost surely, the $r-t-h$ columns in
$T\setminus S$ are linearly independent and lie in $L$ ($\dim L=r-k$),
so $t+h-k\ge 0$, and there exists a fixed subset $J_T\subseteq D\setminus T$
of size $t+h-k$ such that $(T\setminus S)\cup J_T$ is a basis of $L$.
The event that $R_{\mathrm{samp}}$ drops all $j\in T\cap S$, retains all
$j\in T\setminus S$, excludes all $j\in S\setminus T$, and includes all
$j\in J_T$ implies $\widehat{L}=L$ and has conditional probability
\[
 \Bigl(\prod_{j\in T\cap S}p_j\Bigr)\Bigl(\prod_{j\in T\setminus S}(1-p_j)\Bigr)
 (1-q)^{m-h}q^{t+h-k}
 =q^{t-k}(1-q)^m
  \prod_{j\in T\cap S}\left(\frac{p_j q}{1-q}\right)
  \prod_{j\in T\setminus S}(1-p_j).
\]
Averaging over $T$ and applying Jensen's inequality
$\mathbb{E}e^X\ge e^{\mathbb{E}X}$, with $X$ the logarithm of this conditional
probability, gives
\begin{equation}\label{eq:PL}
 P_L:=\Pr(\widehat{L}=L)
 \ge q^{t-k}(1-q)^m
 \prod_{j\in S,\,b_j>0}\left(\frac{p_j q}{1-q}\right)^{b_j}
 \prod_{j\in D,\,b_j>0}(1-p_j)^{b_j}.
\end{equation}
The events $\{\widehat{L}=L\}$ are pairwise disjoint over all flats $L$,
so $\sum_L P_L\le 1$.

Because $q=z^2$, we have
$\nu(m,k)=\sum_{i=0}^k\binom{m}{i}\le z^{-k}\sum_{i=0}^m\binom{m}{i}z^i=z^{-k}(1+z)^m$,
whence $2^{-m}\nu(m,k)^2/(q^{t-k}(1-q)^m)\le q^{-t}C_z^m$ with
$C_z=(1+z)^2/(2(1-z^2))=(1+z)/(2(1-z))$. Dividing~\eqref{eq:NL}
by~\eqref{eq:PL} gives, for every flat $L$,
\[
 \frac{N_L}{2^n P_L}
 \le e^{M/2}q^{-t}\sqrt{\det Q}
 \left(\prod_{a_j>0}\theta_j^{-a_j/2}\right)
 \prod_{j=1}^n\max\left\{
   \frac{B_j^{a_j}}{(1-p_j)^{b_j}},\;
   \frac{C_z(1-q)^{b_j}}{(p_j q)^{b_j}}
 \right\}
\]
(interpreting $(1-p_j)^0=((1-q)/(p_j q))^0=1$ when $b_j=0$). For each $j$
with $b_j>0$, choosing $p_j\in(0,1)$ to equalize the two terms inside the
maximum yields $(B_j^{a_j/b_j}+(1-q)C_z^{1/b_j}/q)^{b_j}$. Summing
$N_L/2^n\le P_L\cdot\max_{L'}(N_{L'}/(2^n P_{L'}))$ against
$\sum_L P_L\le 1$ proves~\eqref{eq:master-general}.

To obtain~\eqref{eq:master-det}, sample an $l$-element subset $T$ of
column indices with probability $(\det V_T)^2$. By Cauchy--Binet these
weights sum to $\det(VV^{\mathsf T})=1$, and every subset with
$\det V_T\ne 0$ satisfies $\operatorname{rank} V_T=l$, hence also
$\operatorname{rank} W_T=l$. By the matrix determinant lemma, the
probability that $j\notin T$ is $\det(I_l-v_j v_j^{\mathsf T})=1-a_j$,
so $b_j=a_j$. Since $z\le 1/3$ implies $C_z\le 1$, columns with $a_j=0$
contribute $\max(1,C_z)=1$, giving~\eqref{eq:master-det}.
\end{proof}

\begin{lemma}[Cosine moment bounds]\label{lem:cos}
Let $a>0$, $\sigma>0$, and $G\sim\mathcal{N}(0,1)$, and write
$\Theta(u)=\sum_{k\in\mathbb{Z}}\exp(-uk^2)$. Then
\begin{equation}\label{eq:cos-quad}
 \mathbb{E}|\cos(\sqrt{a}\,G/\sigma)|^{1/a}
 \le \frac{\sigma}{\sqrt{1+\sigma^2}}\,
     \Theta\!\left(\frac{\pi^2\sigma^2}{2a(1+\sigma^2)}\right),
\end{equation}
and with a quartic correction,
\begin{equation}\label{eq:cos-quartic}
 \mathbb{E}|\cos(\sqrt{a}\,G/\sigma)|^{1/a}
 \le \frac{\sigma}{\sqrt{1+\sigma^2}}
 \left[
   1-\frac{a}{4(1+\sigma^2)^2}+\frac{105a^2}{288(1+\sigma^2)^4}
   +2\sum_{k=1}^{\infty}\exp\!\left(-\frac{\pi^2\sigma^2 k^2}{2a(1+\sigma^2)}\right)
 \right].
\end{equation}
\end{lemma}

\begin{proof}
Integrating $\tan x\ge x$ on $[0,\pi/2)$ gives $\cos x\le\exp(-x^2/2)$
for $|x|<\pi/2$; using $\tan x\ge x+x^3/3$ (from
$(\tan x-x-x^3/3)'=\tan^2 x-x^2\ge 0$) gives
$\cos x\le\exp(-x^2/2-x^4/12)$ on $(-\pi/2,\pi/2)$. Shifting
$x=\sqrt{a}\,G/\sigma$ by the nearest multiple $k\pi$ of $\pi$ and
bounding the indicator of each interval by $1$ yields
\[
 |\cos(\sqrt{a}\,G/\sigma)|^{1/a}
 \le \exp\!\left(-\frac{G^2}{2\sigma^2}-\frac{a G^4}{12\sigma^4}\right)
   +\sum_{k\ne 0}\exp\!\left(-\frac{(G/\sigma-k\pi/\sqrt{a})^2}{2}\right).
\]
Completing the square against the standard Gaussian density
$(2\pi)^{-1/2}\exp(-G^2/2)$ gives, for every $k\in\mathbb{Z}$,
\[
 \mathbb{E}\exp\!\left(-\frac{(G/\sigma-k\pi/\sqrt{a})^2}{2}\right)
 =\frac{\sigma}{\sqrt{1+\sigma^2}}
  \exp\!\left(-\frac{\pi^2\sigma^2 k^2}{2a(1+\sigma^2)}\right).
\]
Dropping the quartic term $-aG^4/(12\sigma^4)$ gives~\eqref{eq:cos-quad}.
Keeping it and using $e^{-u}\le 1-u+u^2/2$ for $u\ge 0$ against the
tilted Gaussian $G\sim\mathcal{N}(0,\sigma^2/(1+\sigma^2))$ (which has
fourth moment $3\sigma^4/(1+\sigma^2)^2$ and eighth moment
$105\sigma^8/(1+\sigma^2)^4$) gives~\eqref{eq:cos-quartic}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ball}]
For the sufficient ball condition, every unit vector $u\in\mathbb{R}^r$
gives support value
$h_Z(u)=\sum_{j=1}^n|u\cdot w_j|\ge\delta^{-1}\sum_{j=1}^n(u\cdot w_j)^2=1/\delta$,
so $Z=W[-1,1]^n$ contains the closed ball of radius $1/\delta$ around
$0$. Whenever $s\in\{-1,1\}^n$ satisfies $Ws\in\operatorname{int}(Z)$,
scaling $Ws$ slightly outward along its ray inside $Z$ and pulling back
gives $y\in(-1,1)^n$ with $Wy=Ws$ (taking $y=0$ if $Ws=0$); then
$\xi=y-s\in\ker W$ satisfies $s_j \xi_j=s_j y_j-1<0$ for all $j$.

At each vertex $x$ of $K$, Lemma~\ref{lem:rounding} with $P=I_r$,
$\theta_j=\sigma^2=\delta^2$, and $\gamma_j=1$ gives a word $s$ agreeing
with $x$ on all frozen coordinates and satisfying
$\|Ws-c\|^2\le M_{\mathrm{proj}}\le r\delta^2$ (since $M\le M_{\mathrm{ind}}\le r$).
By the ball hypothesis, $Ws\in\operatorname{int}(Z)$, so no repair is
needed ($S=\emptyset$, $m=k=0$, $\nu(0,0)=1$). Applying~\eqref{eq:NL} for
the single flat $L=\mathbb{R}^r$ with $\theta_j=\delta^2$ and
Lemma~\ref{lem:cos}~\eqref{eq:cos-quad} yields
\[
 \frac{I(K)}{2^d}
 \le \left(2\sqrt{e}\,\frac{\delta}{\sqrt{1+\delta^2}}\,
     \Theta\!\left(\frac{\pi^2}{2(1+\delta^2)}\right)\right)^r.
\]
The base increases with $\delta$. At $\delta=3/10$, using $\pi>3.14$ we
have $\pi^2/(2\cdot 1.09)>9/2$; since $e^{9/2}>80$ and $k^2\ge k$ for
$k\ge 1$, $\Theta(9/2)<1+2/(80-1)=81/79$. With $\sqrt{e}<5/3$ and
$\sqrt{1.09}>1.04$, the base is at most
$2\cdot(5/3)\cdot(0.3/1.04)\cdot(81/79)<1$, so $I(K)<2^d$.
\end{proof}

\section{Explicit regimes: Proofs of Theorems~\ref{thm:uniform} and~\ref{thm:exceptional}}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Apply~\eqref{eq:master-det} with $P=I_r$ ($t=0$, $l=r$), $\gamma_j=1$,
$\theta_j=\sigma^2$ with $\sigma=3/10$, and $z=1/15$ ($q=1/225$,
$C_z=4/7$). Put $A=(13/50)^2=169/2500=0.0676$. By~\eqref{eq:Mindep},
$M\le rA/\sigma^2$, and $\sqrt{\det Q}=\sigma^r$ cancels
$\prod_{a_j>0}\sigma^{-a_j}$.

For any $a\in(0,A]$, Lemma~\ref{lem:cos}~\eqref{eq:cos-quartic} applies.
Using $\pi>3.14$ and $a\le A$, the tail exponent satisfies
$\pi^2\sigma^2/(2a(1+\sigma^2))>6$. Since $e^6>402$ (by the exponential
series through degree $14$) and $k^2\ge k$ for $k\ge 1$, the noncentral
sum is bounded by $2\sum_{k\ge 1}e^{-6k}<2/401<0.005$. Also
$\sigma/\sqrt{1+\sigma^2}=3/\sqrt{109}<0.2874$ and
\[
 \frac{1}{4(1.09)^2}-\frac{105A}{288(1.09)^4}>0.19,
\]
so we may set $B_j=0.2874(1.005-0.19 a_j)$.

For $E_j=(1-q)C_z^{1/a_j}/q<225(4/7)^{1/a_j}$, the ratio
$(4/7)^{1/a}/a$ is increasing on $(0,A]$ because $\log(7/4)>A$. Using
$(7/4)^{14}>2525$, $1/A-14=2500/169-14>0.79$, and the first three terms
of $\log(7/4)=2\operatorname{artanh}(3/11)>0.559$, the degree-three
Taylor sum of $\exp(0.79\cdot 0.559)$ exceeds $1.55$, so
$(7/4)^{1/A}>2525\cdot 1.55>225/0.0575$. Thus $E_j\le 0.0575\,a_j/A$.

The resulting affine bound
$B_j+E_j\le 0.2874(1.005-0.19 a_j)+0.0575\,a_j/A$ increases with $a_j$,
and at $a_j=A$ it is below $0.343$. Finally,
$A/(2\sigma^2)=169/450<0.376$, and the exponential series through degree four
plus its degree-five term times the geometric tail factor $1/(1-0.376/6)$
gives $\exp(0.376)<1.457$. Since
$\sum a_j=r$, \eqref{eq:master-det} yields
\[
 \frac{I(K)}{2^d}
 =2^r\frac{I(K)}{2^n}
 <(2\cdot 1.457\cdot 0.343)^r
 <1,
\]
proving Theorem~\ref{thm:uniform}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exceptional}]
Note that $\delta>0$ since $\sum_{j=1}^n a_j=r-t\ge 1$.
Apply~\eqref{eq:master-det} with $\gamma_j=1$ and $\theta_j=\sigma^2=\delta^2$,
so $M\le (r-t)\delta^2/\sigma^2=r-t$, $\sqrt{\det Q}=\sigma^{r-t}$
cancels $\prod_{a_j>0}\sigma^{-a_j}$, and $\sum a_j=r-t$. If $B>0$
satisfies $B_j\le B$ for all $a_j>0$ and $p\in(0,1)$ satisfies
\begin{equation}\label{eq:unif-p}
 C_z\left(\frac{(1-p)(1-q)}{Bpq}\right)^{\delta^2}\le 1
 \qquad\text{and}\qquad
 \frac{(1-p)(1-q)}{Bpq}\ge 1,
\end{equation}
then for every $a_j\in(0,\delta^2]$ we have
$E_j/p=((1-q)C_z^{1/a_j})/(pq)\le B/(1-p)$ by the two inequalities
of~\eqref{eq:unif-p}: since the ratio $(1-p)(1-q)/(Bpq)$ is at least $1$, its
$a_j$th power is at most its $\delta^2$th power, and thus
$C_z((1-p)(1-q)/(Bpq))^{a_j}\le 1$.
Since $B_j+E_j=\min_{p'\in(0,1)}\max(B_j/(1-p'),E_j/p')$, this gives
$B_j+E_j\le B/(1-p)$ for every $a_j>0$. Hence~\eqref{eq:master-det}
implies
\begin{equation}\label{eq:exc-prod}
 \frac{I(K)}{2^d}
 \le \left(\frac{2\sqrt{e}\,B}{1-p}\right)^{r-t}
     \left(\frac{2}{q}\right)^t.
\end{equation}
In all three regimes below the first base $2\sqrt{e}\,B/(1-p)$ is less than
$1$. Since $r-t\ge 1$, this already gives $I(K)<2^d$ when $t=0$, and for
$t\ge 1$ we use the lower bound for $r-t$ in terms of $t$.

We use $\pi>3.14$, $\sqrt{e}<1.6488$ (since $e<2.7183<1.6488^2$),
$\Theta(u)<81/79$ for $u\ge 9/2$ (as in Proposition~\ref{prop:ball}),
and $\Theta(u)<61/60$ for $u\ge 4.8$ (since $e^4>2.718^4>54.57$ and
$e^{0.8}>1+0.8+0.32+0.0853+0.0170=2.2223$, so $e^{4.8}>121$ and
$1+2/(121-1)=61/60$). With $\sigma=\delta$, Lemma~\ref{lem:cos}~\eqref{eq:cos-quad} bounds the cosine
moment by $(\delta/\sqrt{1+\delta^2})\,\Theta(\pi^2\delta^2/(2a_j(1+\delta^2)))$.
For fixed $\delta$ this increases with $a_j\le\delta^2$, so we first put
$a_j=\delta^2$. The result $(\delta/\sqrt{1+\delta^2})\,\Theta(\pi^2/(2(1+\delta^2)))$
increases with $\delta$, so its value at the upper bound for $\delta$ is a
valid uniform $B$.
\begin{enumerate}
\item \emph{$t\le r/9$ and $\delta\le 1/6$.}
Take $z=2/9$, $q=4/81$, $C_z=11/14$, $p=2/25=0.08$. The argument of
$\Theta$ at $a_j=\delta^2$ is at least $18\pi^2/37>4.79>9/2$, and
$\delta/\sqrt{1+\delta^2}\le 1/\sqrt{37}<0.1644$, so
$B=0.17>0.1644\cdot(81/79)$ is admissible. Then
$(1-p)(1-q)/(Bpq)=0.92\cdot 77/0.0544<1303$, whereas
$(14/11)^{1/\delta^2}\ge(14/11)^{36}>(5/4)^{36}=(625/256)^9>2.44^9>2989>1303$,
verifying~\eqref{eq:unif-p}. In~\eqref{eq:exc-prod},
$2\sqrt{e}\,B/(1-p)<2(1.65)(0.17)/0.92<0.61$ and $2/q=40.5$. Since
$r-t\ge 8t$ and $0.61^8\cdot 40.5<0.0192\cdot 40.5=0.7776<1$, we get
$I(K)<2^d$.

\item \emph{$t\le r/5$ and $\delta\le 1/8$.}
Take $z=7/25$, $q=49/625=0.0784$, $C_z=8/9$, $p=11/200=0.055$. The argument
of $\Theta$ at $a_j=\delta^2$ is at least $32\pi^2/65>4.85>4.8$, and
$\delta/\sqrt{1+\delta^2}\le 1/\sqrt{65}<0.12404$, so
$B=0.1262>0.12404\cdot(61/60)$ is admissible. Then
$(1-p)(1-q)/(Bpq)=0.945\cdot 0.9216/(0.1262\cdot 0.055\cdot 0.0784)<1601$,
whereas $(9/8)^{1/\delta^2}\ge(9/8)^{64}>1.6018^{16}>2.565^8>6.579^4>43.28^2>1873>1601$,
verifying~\eqref{eq:unif-p}. In~\eqref{eq:exc-prod},
$2\sqrt{e}\,B/(1-p)<2(1.6488)(0.1262)/0.945<0.441$ and
$2/q=1250/49<25.52$. Since $r-t\ge 4t$ and
$0.441^4\cdot 25.52<0.03783\cdot 25.52<0.966<1$, we get $I(K)<2^d$.

\item \emph{$t\le r/3$ and $\delta\le 1/17$.}
Take $z=3/10$, $q=9/100$, $C_z=13/14$, $p=1/50=0.02$. The argument of
$\Theta$ at $a_j=\delta^2$ is at least $289\pi^2/580>4.91>4.8$, and
$\delta/\sqrt{1+\delta^2}\le 1/\sqrt{290}<0.05873$, so
$B=0.0598>0.05873\cdot(61/60)$ is admissible. Then
$(1-p)(1-q)/(Bpq)=0.98\cdot 0.91/(0.0598\cdot 0.02\cdot 0.09)<8286$,
whereas $(14/13)^{1/\delta^2}\ge(14/13)^{289}>(14/13)^{256}>2.9^{16}>65536>8286$,
verifying~\eqref{eq:unif-p}. In~\eqref{eq:exc-prod},
$2\sqrt{e}\,B/(1-p)<2(1.6488)(0.0598)/0.98<0.202$ and $2/q=200/9$.
Since $r-t\ge 2t$ and $0.202^2\cdot(200/9)=0.040804\cdot(200/9)<0.907<1$,
we get $I(K)<2^d$. \qedhere
\end{enumerate}
\end{proof}

\section{Nested spectral versus independent-set rounding}\label{sec:example}

We conclude by showing that the nested least-eigenvalue cost $M$ in
Theorem~\ref{thm:master} can strictly improve upon the independent-set
cost $M_{\mathrm{ind}}$ of~\eqref{eq:Mindep} when large
columns are nearly parallel. The comparison is made at fixed uniform weights
$\theta_j$; it does not say that $M_{\mathrm{ind}}$ fails for every admissible
choice of the $\theta_j$. For example, with $\theta_j=0.3$ on the first group
of columns in Proposition~\ref{prop:example} and $\theta_j=0.02$ on the second,
$M_{\mathrm{ind}}$ also suffices near the matrix $W_0$ of that proposition,
and in codimension two the conjecture is known for every
$W$ by \cite{G}. The example shows that the choice between $M$ and
$M_{\mathrm{ind}}$ can decide the outcome at given parameters.

\begin{proposition}[Codimension-two perturbation family]\label{prop:example}
Take $r=2$, $n=213$, $P=I_2$, and let $W_0\in\mathbb{R}^{2\times 213}$
have its first $13$ columns equal to $(1/\sqrt{13},0)^{\mathsf T}$ and
its remaining $200$ columns equal to $(0,1/\sqrt{200})^{\mathsf T}$.
Fix parameters $\gamma_j=1$, $\theta_j=\sigma^2$ with $\sigma=3/10$,
$z=1/15$, and the uniform cosine bound $B_j=3/10$. Then there exist
arbitrarily small perturbations $W$ of $W_0$ with orthonormal rows whose
first two columns are linearly independent. For every sufficiently small
such perturbation $W$ and every $c\in\mathbb{R}^2$ such that
$K=\{x\in[-1,1]^{213} : Wx=c\}$ meets $(-1,1)^{213}$, the nested
spectral bound~\eqref{eq:master-det} proves $I(K)<2^{211}$, whereas
replacing $M$ by $M_{\mathrm{ind}}$ in~\eqref{eq:master-det} at the
same parameters yields a bound strictly greater than $2^{-2}$.
\end{proposition}

\begin{proof}
Adding a small nonzero second entry to the first column of $W_0$ and
orthonormalizing the two rows produces arbitrarily small perturbations
$W$ with $WW^{\mathsf T}=I_2$ and linearly independent first two columns.
With $\theta_j=\sigma^2=0.09$ and $\gamma_j=1$, we have
$R=\sigma^{-1}W$ and $\sigma^2 M=\max_{(j_1,j_2)}(\|w_{j_1}\|^2+\lambda_W(\{j_1,j_2\}))$,
where $\lambda_W(F)$ is the least eigenvalue of the Gram matrix of
$\{w_j:j\in F\}$.

At $W_0$, every column has $\|w_{j_1}\|^2\le 1/13$. For any pair
$(j_1,j_2)$, $\lambda_{W_0}(\{j_1,j_2\})=0$ if both columns lie in the
same group, and $\lambda_{W_0}(\{j_1,j_2\})=\min(1/13,1/200)=1/200$ if
they lie in different groups. Hence
$\sigma^2 M(W_0)\le 1/13+1/200=213/2600<0.082<0.083$. By the continuity
statement in Lemma~\ref{lem:rounding}, $\sigma^2 M(W)<0.083$ throughout
a neighborhood of $W_0$. In contrast, along the perturbed matrices with
independent first two columns, both have squared norm converging to
$1/13$, so $\sigma^2 M_{\mathrm{ind}}(W)>0.15$ near $W_0$.

At $W_0$, Lemma~\ref{lem:cos}~\eqref{eq:cos-quad} gives an argument
of $\Theta$ of at least $\pi^2(0.09)(13)/(2\cdot 1.09)>5$ for both groups, so
$\Theta<1+2/(e^5-1)<1+2/140$, and $\sigma/\sqrt{1+\sigma^2}<0.288$,
giving product $<0.293<0.30$. By continuity of
$a\mapsto\mathbb{E}|\cos(\sqrt{a}\,G/\sigma)|^{1/a}$, the bound
$B_j=0.30$ remains valid for every column in a neighborhood of $W_0$.

With $z=1/15$, $q=1/225$, $(1-q)/q=224$, and $C_z=4/7$, at $W_0$ the
terms $E_j=224(4/7)^{1/a_j}$ equal $224(4/7)^{13}\in(0.15,0.16)$ in the
first group and $224(4/7)^{200}<0.001$ in the second group. Both bounds
persist in a neighborhood of $W_0$, while the sum of $a_j$ over each
group tends to $1$. Therefore, near $W_0$, the right-hand side
of~\eqref{eq:master-det} multiplied by $2^2=4$ is strictly below
\[
 4\exp\!\left(\frac{0.083}{0.18}\right)\cdot(0.30+0.16)\cdot(0.30+0.001)
 =4\exp\!\left(\frac{83}{180}\right)\cdot 0.46\cdot 0.301<1,
\]
proving $I(K)<2^{211}$. With $M_{\mathrm{ind}}$ in place of $M$ at the
same parameters and $B_j=0.30$, the corresponding expression is strictly
above
\[
 4\exp\!\left(\frac{0.15}{0.18}\right)\cdot 0.45\cdot 0.30
 =4\exp\!\left(\frac{5}{6}\right)\cdot 0.135>1.
\]
(Indeed $\exp(83/180)<1.59$ and $4(1.59)(0.46)(0.301)<0.89<1$, while
$\exp(5/6)>1+5/6+25/72>2.18$ and $4(2.18)(0.135)>1.17>1$.)
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}